\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\DeclareMicrotypeSet{latintext}{encoding={T1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{latintext}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{contintegraldisplay}{222E}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{tildewide}{007E}
\fi
\hypersetup{hidelinks,bookmarksdepth=2,pdfauthor={Haibo Lu},
  pdftitle={Limit cycles of Abel equations in Chebyshev spaces of dimension four and higher}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\cD}{\mathcal D}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\title[Abel equations in Chebyshev spaces]{Limit cycles of Abel
equations in Chebyshev spaces of dimension four and higher}
\author{Haibo Lu}
\address{Shanghai Institute of Technology, Shanghai, China}
\date{}
\begin{abstract}
Huang, Tian and Zhao asked whether the dimension of a common
extended Chebyshev space for the coefficients of a reduced Abel
equation bounds the number of limit cycles. We prove that no such
bound holds in any dimension $d\ge4$, even for polynomial spaces
with a positive generator. In dimension four we adjoin a polynomial
to $1,t,t^2$ for each finite list of distinct nonzero real numbers.
We realize exactly these nonzero closed initial values with arbitrary
multiplicities and any multiplicity at least two at zero.
In dimension four we also construct a smooth equation with infinitely
many isolated closed solutions whose initial values approach both
ends of a bounded return domain. In another smooth equation the
return is defined on the real line and its nonzero fixed points form
a positive sequence tending to infinity with prescribed multiplicities.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
If every nonzero linear combination of the coefficients of an
Abel equation has at most three zeros, how many limit cycles can
the equation have? We consider
\begin{equation}\label{eq:abel}
 x'=A(t)x^3+B(t)x^2,\qquad 0\le t\le T,
\end{equation}
where $T>0$ and $A,B$ are continuous and real. Following
Huang, Tian and Zhao \cite[\S1]{HTZ}, we call a solution
\emph{closed} if it exists on $[0,T]$ and $x(T)=x(0)$.
A \emph{limit cycle} is an isolated closed solution.
The coefficients need not have equal values at the two endpoints.

Huang, Tian and Zhao \cite[Theorem~1]{HTZ} proved a sharp bound of
two nonzero limit cycles, counted with multiplicity, when $A,B$
belong to a common three-dimensional extended Chebyshev space with
a positive generator. In their version of the Smale--Pugh problem
\cite[question after Theorem~4]{HTZ} they ask for a bound depending
only on the dimension, starting with dimension four.
For every fixed $d\ge4$ we obtain arbitrarily many simple nonzero
cycles by varying the $d$-dimensional polynomial space
(Corollary~\ref{cor:dimension}). In dimension four we can prescribe
the entire finite list. With smooth coefficients a single equation
can have infinitely many limit cycles.

\subsection{The coefficient space and the finite prescription}
For the coefficient space we follow \cite[\S1]{HTZ}, counting zeros
on $[0,T)$ and requiring the first generator $f_0$ to be positive
on $[0,T]$. The zero bounds in our examples hold on the closed
interval. Derivatives at endpoints are one-sided. A zero at which all
derivatives through order $j$ vanish counts at least $j+1$ times.

\begin{definition}\label{def:et}
Linearly independent functions $f_0,\ldots,f_n$ in
$C^n[0,T)\cap C[0,T]$ form an \emph{extended Chebyshev system}
(ET) on $[0,T)$ if every nonzero member of their span has at most
$n$ zeros there, counting multiplicities. The system is
\emph{extended complete Chebyshev} (ECT) if the bound is $j$ for
the span of $f_0,\ldots,f_j$ for each $0\le j\le n$. On $[0,T]$
we require $C^n$ regularity and count zeros also at $T$.
\end{definition}

To count closed solutions, let $\Pi(r)=x(T,r)$ be the return
of the solution with $x(0,r)=r$.
Its domain $\cD$ consists of all $r\in\R$ for which this solution
exists on $[0,T]$. At an isolated fixed point $r$ let $m(r)$ be
the order of vanishing of $\Pi-\id$ there. A simple fixed point is
hyperbolic. Since $\Pi(0)=0$ and $\Pi'(0)=1$, we count zero separately.

The restriction $m(0)\ge2$ is sufficient for any finite prescription.
Where $A,B$ are differentiable, write $W=AB'-A'B$.

\begin{mainthm}\label{thm:finite}
Let $T>0$ and $k\ge0$. Given $k$ distinct nonzero real numbers
$r_1,\ldots,r_k$ and integers $m_0\ge2$, $m_i\ge1$ for $1\le i\le k$,
put
\[
 N=m_0-2+\sum_{i=1}^k m_i.
\]
There is a polynomial $f$ of degree at most $\max(3,2N-2)$ for
which $(1,t,t^2,f)$ is ECT on $[0,T]$ and there are $A,B$ in its
span such that the fixed points of $\Pi$ are exactly
$0,r_1,\ldots,r_k$, of orders $m_0,m_1,\ldots,m_k$, respectively.
If $N\ge1$, we can require simultaneously that
\begin{itemize}
\item $A,B$ are strictly increasing with distinct simple interior
zeros and $B$ is affine,
\item every nonzero member of $\Span(A,B)$ takes both signs and
some member has three simple interior zeros,
\item $W$ has just one zero, simple and interior.
\end{itemize}
\end{mainthm}

By allowing the polynomial degree to grow, Lins Neto \cite{LinsNeto}
obtained at least $K$ cycles for any $K\ge1$, as recalled in
\cite[\S1, after (2)]{HTZ}.
In Theorem~\ref{thm:finite} we can choose a new fourth polynomial
$f$ for each list. Its degree may grow even though $f$ can be as
close to $t^3$ as desired in any fixed $C^q$ norm. Bounds for fixed
degrees of $A$ and $B$ in $t$, including the sharp count when both
degrees are at most three, are separate questions.

In \cite[Problem~1]{HTZ2} the same dimension question for
\eqref{eq:abel} concerns ordinary Chebyshev systems on $[0,T)$,
still continuous up to $T$ with $f_0>0$ on $[0,T]$. Only distinct
zeros count in this condition. Since ET implies it, taking $m_i=1$
for $i\ge1$ in Theorem~\ref{thm:finite} gives a negative answer.

In a three-dimensional ET space, $A,B\in C^2[0,T)$. If they are
independent and $W(t_0)=0$ there, some nonzero $g\in\Span(A,B)$
satisfies $g(t_0)=g'(t_0)=0$. The ET bound gives $g''(t_0)\ne0$
and excludes other zeros on $[0,T)$. Hence $g$ has constant weak sign
on $[0,T]$ by Taylor's theorem and continuity at $T$, as in the proof
of \cite[Proposition~8]{HTZ}. For smooth $A,B$ this gives at most
one nonzero cycle by \cite[Theorem~A]{AGG}. With three zeros allowed,
a double zero leaves room for a sign change. Theorem~\ref{thm:finite}
realizes arbitrary finite counts with just one simple zero of $W$.

On $[-1,1]$ we perturb $x'=ux^2$. Since its solutions are even,
an odd cubic in the perturbation of $A$ can keep the third derivative
positive without affecting the first variation of the return. We use
the even part to interpolate a Cauchy integral of the type studied
by Briskin and Yomdin \cite{BrY} and obtained in
\cite[Lemma~3.2]{HTZ2} for $p=2$, $q=3$.

For these powers Huang, Tian and Zhao \cite[Theorem~2.1(iii)]{HTZ2}
bound the number of roots $r\ne0$ of a nontrivial first variation
in the unperturbed domain, counting multiplicities. In each truncation
of their sequence of analytic generators, take the even parts in order
and omit the identically zero terms. Hypothesis (H$_2$) requires this
list to be a complete Chebyshev system. In our variables, each nontrivial
combination of its first $j$ members must have at most $j-1$ distinct
isolated zeros on $(0,1)$. For $N\ge4$ the ordered basis $(1,u,u^2,f)$
of \eqref{eq:finite} with the interpolating polynomial from Lemma~\ref{lem:interpolate}
fails this test at $j=3$. We adjust the interpolation for the actual
return and exclude closed solutions escaping every compact subset
of the unperturbed domain.

\subsection{Infinite sets of closed initial values}
For a fixed equation, the return is analytic on an open interval.
If it is the identity near zero we call the equation a \emph{center}.
Otherwise the fixed points form a discrete, hence at most countable,
set. The infinite families of \cite[Theorem~6.1]{FRY} concern complex
solutions continued along paths which may vary with the solution.
Here each closed solution traverses the same real interval.

At a fixed point $r$ of order $k$ we call the sign of the coefficient
of $(s-r)^k$ in $\Pi(s)-s$ the \emph{leading sign}. For each choice
of orders and signs along two infinite sequences we construct one
smooth equation.

\begin{mainthm}\label{thm:infinite}
Fix $T>0$ and an integer $M\ge2$. For each $\theta=\pm1$ let
$k_{\theta,n}\ge1$ be integers and $s_{\theta,n}\in\{-1,1\}$,
$n\ge1$. There are smooth $f,A,B$ on $[0,T]$ with
$(1,t,t^2,f)$ ECT there and $A,B$ in its span such that
$\cD$ is bounded and $m(0)=M$. On each side $\sgn r=\theta$ there
is a sequence of limit cycles of orders $k_{\theta,n}$ and leading
signs $s_{\theta,n}$ whose initial values tend monotonically to the
corresponding endpoint of $\cD$.
\end{mainthm}

Theorem~\ref{thm:infinite} prescribes subsequences. One equation
can have infinitely many cycles of each order on both sides of zero.
Other cycles may intervene. Between two simple positive fixed points
with the same leading sign, $\Pi-\id$ must vanish again by continuity.

In a different smooth equation we obtain a complete list tending to
infinity, with prescribed orders and strict lower bounds on positions.

\begin{mainthm}\label{thm:halfopen}
Given $T>0$, integers $k_n\ge1$ and numbers $L_n>0$ for $n\ge1$,
there are $f,A,B$ smooth on $[0,T]$ and real analytic on $[0,T)$
with $(1,t,t^2,f)$ ECT on $[0,T]$ and $A,B$ in its span such that
$\cD=\R$ and $m(0)=2$. The nonzero closed initial values are
exactly a strictly increasing sequence $r_n\to+\infty$ with
\[
 r_n>L_n,\qquad m(r_n)=k_n,\qquad
 \text{leading sign at }r_n=(-1)^{k_1+\cdots+k_n}.
\]
Both coefficients are strictly increasing with distinct simple
interior zeros, $A$ is affine, and $W$ has just one zero, simple
and interior.
\end{mainthm}

In both infinite constructions we match two solutions at an interior
time. For Theorem~\ref{thm:infinite} we vary the equation near that
time, where a solution can escape to infinity. Different powers of
the reciprocal amplitude distinguish the two signs.
For Theorem~\ref{thm:halfopen} we vary the equation near $T$.
The function $H$ in \eqref{eq:onecontact} is the sum of a monomial
and an integral with a square-root kernel. By counting its zeros we
control the sign between successive contacts while preserving the
earlier multiplicities.

\noindent\textbf{Organization.}
Section~\ref{sec:returns} relates multiplicities to the two ways
of matching solutions. Section~\ref{sec:prescribe} proves
Theorem~\ref{thm:finite} by interpolation and estimates at both ends
of the return domain. In Section~\ref{sec:infinite} we prove
Theorem~\ref{thm:infinite} by varying the two maps from the interior
time to the endpoints. For Theorem~\ref{thm:halfopen},
Section~\ref{sec:analytic} constructs a polynomial equation with
high order contact at infinity. Section~\ref{sec:exhaustion} splits
off one finite contact at a time.

\noindent\textbf{Conventions and notation.}
All spans are real. Smooth means $C^\infty$. A jet through order $j$
includes the value and all derivatives through order $j$.
We write $[z^j]F$ for a Taylor coefficient. We use increasing affine
changes of time, multiplying both coefficients by the derivative
of the old time with respect to the new one.
\section{The real return and matching at an interior time}\label{sec:returns}
The finite prescription requires control up to the ends of $\cD$.
For the infinite prescriptions the ends themselves determine where
the cycles accumulate. We first record the properties of the return
needed in both settings.

\begin{proposition}\label{prop:return}
For \eqref{eq:abel} with continuous $A,B$ the domain $\cD$ is an
open interval containing zero. On $\cD$ the return is real analytic, $\Pi'>0$ and
\begin{equation}\label{eq:reduced}
 \Pi(r)-r=r\Pi(r)G(r),\qquad
 G(r)=\int_0^T \big(B(t)+A(t)x(t,r)\big)\dd t.
\end{equation}
Either $\Pi=\id$ throughout $\cD$, or every fixed point is isolated.
In the latter case $m(0)=2+\ord_0 G$, $m(r)=\ord_r G$ at nonzero
fixed points, and accumulation is possible only at the ends of $\cD$.
\end{proposition}

\begin{proof}
Continuous dependence gives openness. By uniqueness, solutions
with intermediate initial values stay between any two solutions
defined on $[0,T]$ and thus exist throughout that interval. In
particular $x(t,r)$ retains the sign of $r$.
At a finite endpoint of $\cD$ the maximum of $|x(t,r)|$ tends to
infinity. A bounded subsequence would have uniformly bounded
derivatives and yield a solution at the endpoint by compactness.

Along each real solution we can cover $[0,T]$ by finitely many short
intervals on which complex Picard iteration converges uniformly for
nearby initial values. The iterates are holomorphic in those data.
This proves real analyticity, also jointly in parameters on which
the coefficients depend analytically in the uniform norm. The
variational equation gives
\[
 \Pi'(r)=\exp\int_0^T(3Ax^2+2Bx)\dd t.
\]
For $r\ne0$ we integrate $(1/x)'=-Ax-B$ to obtain
\eqref{eq:reduced}, which extends to zero. Now $\Pi'(0)=1$,
so $r\Pi(r)$ has order two at zero. The remaining assertions
follow from the identity theorem.
\end{proof}

In particular $G(0)=\int_0^T B\dd t$. If $A,B$ are dependent,
write $x'=p(t)F(x)$ with $F(x)=a_3x^3+a_2x^2$. Outside the
equilibria, $\int_r^{x(t,r)}\dd s/F(s)=\int_0^t p(\tau)\dd\tau$.
Thus either the return is the identity or only equilibria close.
To obtain more than one nonzero cycle we need independent
coefficients.

\subsection{Outward and inward integration}
We now give two ways of comparing solution arcs without continuing
them through a singularity. In time $-1\le u\le c$ with $c>0$,
fix a sign $\theta=\pm1$ and put $v=1/|x|$. Then
\[
 x=\theta/v,\qquad \frac{\dd v}{\dd u}=-\frac{A(u)}v-\theta B(u).
\]
Let $Y_L$ and $Y_R$ be the maps taking the starting value of $v$
to its terminal value on $[-1,0]$ and $[0,c]$, respectively.
We suppress $\theta$ in the notation. Figure~\ref{fig:matching} shows the data for each
choice of direction. The solid arrows follow increasing $u$ and the
dashed arrows decreasing $u$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\small, >=Stealth,
  forward/.style={line width=1.05pt,draw=teal!82!blue,->},
  backward/.style={line width=1.05pt,draw=orange!78!brown,
    dash pattern=on 3.4pt off 2pt,->},
  map/.style={midway,above,font=\small,text=black},
  datum/.style={inner xsep=4pt,inner ysep=1pt}]
  \node at (2.55,0) {$u=-1$};
  \node at (6.3,0) {$u=0$};
  \node at (10.05,0) {$u=c$};
  \node[anchor=west] at (0,-0.94) {Outward};
  \node[datum] (OL) at (2.55,-0.94) {$Y_L(h)$};
  \node[datum] (OM) at (6.3,-0.94) {$h$};
  \node[datum] (OR) at (10.05,-0.94) {$Y_R(h)$};
  \draw[backward] (OM) -- node[map] {$Y_L$} (OL);
  \draw[forward] (OM) -- node[map] {$Y_R$} (OR);
  \node[anchor=west] at (0,-2.01) {Inward};
  \node[datum] (IL) at (2.55,-2.01) {$h$};
  \node[datum] (IM) at (6.3,-2.01) {$Y_L(h)=Y_R(k)$};
  \node[datum] (IR) at (10.05,-2.01) {$k$};
  \draw[forward] (IL) -- node[map] {$Y_L$} (IM);
  \draw[backward] (IR) -- node[map] {$Y_R$} (IM);
\end{tikzpicture}
\caption{Reciprocal amplitudes for the two matching conditions.}
\label{fig:matching}
\end{figure}

In each application the arcs stay positive, the maps are smooth
on $(0,\infty)$, $Y_j'>0$ and $Y_j(+\infty)=+\infty$ for $j=L,R$.
Write $Y_j(0)$ for the right limit. Two positive arcs agreeing at
$u=0$ join to a solution by uniqueness. In either direction we
detect closure by the difference $D(h)=Y_R(h)-Y_L(h)$.

\noindent\textbf{Outward integration.}
Starting at $u=0$ with $v=h$ gives
\begin{equation}\label{eq:outmatch}
 \Pi\big(\theta/Y_L(h)\big)=\theta/Y_R(h),\qquad h>0 .
\end{equation}
Every solution of sign $\theta$ on the full interval arises this
way by restriction to $u=0$. The initial values range over $0<\theta r<1/Y_L(0)$, with
$1/0=+\infty$ here. The displacement in \eqref{eq:outmatch} is
$-\theta D(h)/(Y_L(h)Y_R(h))$. The change $h\mapsto r$ has derivative
of sign $-\theta$, so the order of each zero is preserved.

\noindent\textbf{Inward integration.}
If $Y_L(0)\ge Y_R(0)$, every $h>0$ gives a unique $k>0$ with
$Y_R(k)=Y_L(h)$. We obtain
\begin{equation}\label{eq:inmatch}
 D(h)=Y_R(h)-Y_R(k),\qquad
 \Pi(\theta/h)-\theta/h=\theta/k-\theta/h=\theta\frac{h-k}{hk}.
\end{equation}
Since $Y_R'>0$, the quotient $D(h)/(h-k)$ extends smoothly and
positively across each contact $h=k$. The displacement and $D$ thus have the same order. On the positive
branch their leading signs in $r$ and $h$ differ by the factor
$(-1)^j$ at a zero of order $j$.
\section{A polynomial with prescribed closed initial values}\label{sec:prescribe}
We prove Theorem~\ref{thm:finite} by starting with a center and
prescribing the zeros of its first variation. On $[-1,1]$ the
equation $x'=u x^2$ has the solutions
\begin{equation}\label{eq:base}
 x(u,r)=\frac r{1+rs(u)},\qquad s(u)=\frac{1-u^2}{2},\qquad r>-2.
\end{equation}
We may assume all the $r_i$ lie in $(-2,\infty)$. Indeed, we can
first realize $\gamma r_i$ for small $\gamma>0$ and then divide $x$
by $\gamma$. This multiplies $A,B$ by $\gamma^2,\gamma$,
respectively, and preserves all orders.

\subsection{Interpolation with a positive remainder}
Let $\mu$ be the image of Lebesgue measure on $[-1,1]$ under
$u\mapsto s(u)$. Its support is $[0,1/2]$. Integrating
\eqref{eq:base} against an even polynomial leads to the function
\begin{equation}\label{eq:cauchy}
 F(r)=2\beta+c\int_0^{1/2}\frac{r\,p(s)}{1+rs}\dd\mu(s),
 \qquad c>0,\quad r>-2 .
\end{equation}
We need both a nonsingular interpolation system and a formula that
excludes excess multiplicity. A node occurring $j$ times requires
vanishing through derivative order $j-1$.

\begin{lemma}\label{lem:interpolate}
Given $N\ge1$ nodes $\xi_1,\ldots,\xi_N$ in $(-2,\infty)$,
possibly repeated, there is a unique monic polynomial $p$ of degree
$N-1$ and a unique $\beta\in\R$ for which $F$ vanishes at the
nodes. The derivative of the jet conditions in $\beta$ and the
lower coefficients of $p$ is invertible. The roots of $p$ are
simple and in $(0,1/2)$. With $D(s)=\prod_{i=1}^N(1+\xi_i s)$,
\begin{equation}\label{eq:product}
 F(r)= c(-1)^{N-1}\prod_{i=1}^N(r-\xi_i)
 \frac{\displaystyle\int_0^{1/2}
       \frac{p(s)^2}{(1+rs)D(s)}\dd\mu(s)}
      {\displaystyle\prod_{p(v)=0}(1+rv)} .
\end{equation}
In particular the prescribed zeros exhaust the zeros of $F$ with
multiplicity.
\end{lemma}

\begin{proof}
The divided difference of order $j\ge1$ of $r/(1+rs)$ on the first
$j+1$ nodes is $(-s)^{j-1}/\prod_{i=1}^{j+1}(1+\xi_i s)$, by
subtraction and continuity at coincident nodes. By Newton
interpolation the jet conditions are equivalent to vanishing of
the initial divided differences of $F$ of orders $0,\ldots,N-1$.
Over the common denominator $D(s)$ the numerators for positive orders
are
\[
 (-s)^{j-1}\prod_{i=j+2}^N(1+\xi_i s),\qquad 1\le j<N .
\]
Their distinct orders at zero give a basis in degree at most $N-2$.
Thus $p$ is the monic orthogonal polynomial for $\dd\mu/D$ in
degree $N-1$. The Gram matrix is positive definite and the value
at $\xi_1$ determines $\beta$. This proves invertibility also for
$N=1$, when $p=1$. If $p$ had fewer than $N-1$ sign changes in
$(0,1/2)$, multiplying by the product of its interior sign-changing
linear factors would contradict orthogonality.

Appending $r$ to the nodes and taking the divided difference of
order $N$ gives, off the nodes,
\[
 \frac{F(r)}{\prod_i(r-\xi_i)}
 =c(-1)^{N-1}\int_0^{1/2}
      \frac{s^{N-1}p(s)}{(1+rs)D(s)}\dd\mu(s).
\]
For $r\ne0$ the polynomial
$s^{N-1}\prod_{p(v)=0}(1+rv)-p(s)$ vanishes at $s=-1/r$.
Its quotient by $1+rs$ has degree at most $N-2$ or is zero.
Integrating that quotient against $p\,\dd\mu/D$ gives zero, which
yields \eqref{eq:product} by continuity also at $r=0$.
The integral and all factors in the denominator are positive.
\end{proof}

\subsection{From the first variation to the return}\label{sec:variation}
For $N\ge1$ use $m_i$ copies of each $r_i$ and $m_0-2$ copies of zero
in Lemma~\ref{lem:interpolate}. The resulting $p$ is independent of
$c$. We fix $c$ small and vary $\beta$ and the lower coefficients
of $p$ in the family
\begin{equation}\label{eq:finite}
 A=\eps f,\qquad B=u+\eps\beta,\qquad
 f(u)=u^3+u+c\,p(s(u)).
\end{equation}
For the solution $x_\eps=x_{\eps,\beta,p}$ with $x_\eps(-1,r)=r$,
\eqref{eq:reduced} gives
\begin{equation}\label{eq:actual}
 \Pi_\eps(r)-r=\eps r\Pi_\eps(r)F_\eps(r),\qquad
 F_\eps(r)=2\beta+\int_{-1}^1 f(u)x_\eps(u,r)\dd u.
\end{equation}
At $\eps=0$ the odd terms cancel by \eqref{eq:base}, so $F_0=F$
in \eqref{eq:cauchy}. The first variation $r^2 F(r)$ agrees with
\cite[Lemma~3.2]{HTZ2} for $P_1=\beta$, $Q_1=f$.

For $p$ from Lemma~\ref{lem:interpolate} the even parts of
$(1,u,u^2,f)$ are $(1,0,u^2,c\,p(s(u)))$. Since $s'(u)=-u$,
the last has $N-1$ simple zeros on $(0,1)$. For $N\ge4$ this exceeds
the bound of two in \cite[(H$_2$)]{HTZ2} for the three retained functions.
For these $N$, subtracting the means of $u^2$ and $f$ as in
\cite[(5)]{HTZ2} preserves each initial span of the triple, since
the first function is $1$.

By the proof of Proposition~\ref{prop:return}, $F_\eps$ is jointly
analytic in $r,\eps,\beta,p$ near the unperturbed data on compact
subintervals of $(-2,\infty)$. The implicit function theorem and
Lemma~\ref{lem:interpolate} give analytic choices $p_\eps,\beta_\eps$
through $p,\beta$ preserving all prescribed jets. Since $p_\eps\to p$,
the $N-1$ simple roots persist in $(0,1/2)$, so the same violation
holds for $N\ge4$. Denote the corresponding generator by $f_\eps$
and its limit by $f_*=u^3+u+c\,p(s(u))$.

At each node $\xi$ of multiplicity $j$,
$F_\eps(r)/(r-\xi)^j$ is analytic in $(\eps,r)$ and nonzero at
$(0,\xi)$ by \eqref{eq:product}. Away from these neighborhoods,
uniform convergence excludes other zeros on compact subintervals.
We must still exclude closed initial values $r$ leaving every such
compact interval as $\eps\downarrow0$, possibly with $r\le-2$.

\subsection{Exclusion at the two ends}
The roots of $p$ lie strictly between $0$ and $1/2$. Consequently,
for small $c>0$,
\begin{equation}\label{eq:asym}
 \begin{gathered}
 f_*(-1)<0<f_*(1),\qquad f_*(0)=c\,p(1/2)\ne0,\\
 f_*(-1)+f_*(1)=2c\,p(0)\ne0 .
 \end{gathered}
\end{equation}
The endpoint sum controls large positive amplitudes. For negative
solutions it is the value at the interior time $u=0$ that matters.

\begin{lemma}\label{lem:boundary}
If $f_\eps\to f_*$ in $C^1$, \eqref{eq:asym} holds and $\beta_\eps$
stays bounded, then a single compact subinterval of $(-2,\infty)$
contains all closed initial values of \eqref{eq:finite} with
$f=f_\eps$, $\beta=\beta_\eps$ for all sufficiently small $\eps>0$.
\end{lemma}

\begin{proof}
Otherwise we can take $\eps\downarrow0$ and closed initial values
leaving every compact subinterval of $(-2,\infty)$. Passing to a
subsequence we treat the two possible signs separately.

\noindent\textbf{Case 1. Positive solutions.}
Here $r\to+\infty$. The reciprocal $y=1/x$ has common endpoint
value $h=1/r\to0$. By integrating its equation we obtain
\begin{equation}\label{eq:positive}
 y'=-u-\eps\beta_\eps-\eps f_\eps/y,\qquad
 \int_{-1}^1 f_\eps(u)/y(u)\dd u=-2\beta_\eps .
\end{equation}
Inward from either endpoint, $z(t)=y(-1+t)$ or $z(t)=y(1-t)$
satisfies on a fixed small $[0,d]$
\[
 z'=1-t+O(\eps)+\eps a_\eps(t)/z,\quad z(0)=h,\quad
 0<c_1\le a_\eps(t)\le c_2 .
\]
Indeed $a_\eps(t)$ equals $-f_\eps(-1+t)$ or $f_\eps(1-t)$,
respectively. Thus $z\ge h+t/2$ and $z^2\ge2c_1\eps t$.
Integration using the latter bound yields
\[
 z(t)=h+t-t^2/2+O(\eps t+\sqrt{\eps t}),\qquad
 \int_0^d\frac{\dd t}{z(t)}=\log\frac1{h+\eps}+O(1).
\]
For the integral, the part up to $\eps$ is bounded by the square
root estimate. On $[\eps,d]$ the error in replacing $1/z$ by
$1/(h+t)$ is $O(1+\eps/t+\sqrt\eps\,t^{-3/2})$, with bounded
integral. Freezing $f_\eps$ at the respective endpoint costs $O(1)$
since $t/z\le2$. In the interior $[-1+d,1-d]$ we have $y\to s$
uniformly by continuous dependence from $-1+d$. Thus the integral
in \eqref{eq:positive} is
\[
 (f_\eps(-1)+f_\eps(1))\log\frac1{h+\eps}+O(1),
\]
which is unbounded by \eqref{eq:asym}.

\noindent\textbf{Case 2. Negative solutions.}
Now $v=-1/x>0$ satisfies
\begin{equation}\label{eq:negative}
 v'=u+\eps\beta_\eps-\eps f_\eps/v,\qquad
 \int_{-1}^1 f_\eps(u)/v(u)\dd u=2\beta_\eps .
\end{equation}
We may assume $v(-1)=v(1)\to h\in[0,1/2]$, including the possibility
that $r$ stays below $-2$. Since $|(v^2)'|\le C(1+v^2)$, the
squares are bounded and equicontinuous. A subsequence of $v$
converges uniformly to $v_0\ge0$ with $v_0'=u$ wherever $v_0>0$.
On $(-1,0)$ each positive component extends to $-1$ by monotonicity.
On $(0,1)$ it extends to $1$. Hence $v_0=\max(h-s,0)$.

If $h<1/2$, take a closed interval of positive length near zero with
$v_0=0$ and $u f_*(0)<0$. For small $\eps$ we have $u f_\eps(u)<0$
there. Since $|u|$ is bounded away from zero, \eqref{eq:negative}
gives $u v'\ge u^2/2$, contrary to uniform convergence to zero.
If $h=1/2$ then $v_0=u^2/2$. Near zero the integrand in
\eqref{eq:negative} has constant sign and its absolute integral
tends to infinity by Fatou's lemma. The remaining integral is bounded,
again a contradiction.
\end{proof}

\subsection{The geometry of the coefficient span}
We finish by choosing the small parameters in the order needed for
the ECT condition and the zeros of $W$.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
For $N\ge1$ first fix $c>0$ small, then take $\eps>0$ sufficiently
small depending on $c$. Enlarge the compact interval of
Lemma~\ref{lem:boundary} within $(-2,\infty)$ to include all nodes
and zero in its interior. The return exists throughout this
interval for small $\eps$. By Section~\ref{sec:variation}, analytic
division gives the prescribed orders at the nodes and uniform
convergence excludes further zeros of $F_\eps$ outside their
neighborhoods. In \eqref{eq:actual} the factor $r\Pi_\eps(r)$ adds
exactly two at zero, including when $m_0=2$. By
Lemma~\ref{lem:boundary} the list is complete.

We have $f_\eps'>0$ and $f_\eps'''>0$ by comparison with $u^3+u$.
By repeated applications of Rolle's theorem with multiplicities,
$(1,u,u^2,f_\eps)$ satisfies Definition~\ref{def:et} for every
initial segment. Both $A$ and $B$ have simple interior zeros,
distinct because $f_*(0)\ne0$. Every nonzero combination of $u^3+u$
and $u$ takes both signs by oddness and independence. By compactness
of the unit circle of coefficient pairs, this persists for
$(f_\eps,B)$. In particular $f_\eps-3B/2$ has three simple interior
zeros by comparison with $u^3-u/2$.

To count zeros of $W$ we study $Bf_\eps'-f_\eps=-W/\eps$.
As $\eps\to0$ this tends to $J_c(u)=2u^3+c(uP'-P)$ with
$P(u)=p(s(u))$. All zeros of $J_c$ on $[-1,1]$ have
$|u|=O(c^{1/3})$, and $J_c(c^{1/3}w)/c$ tends to $2w^3-p(1/2)$
in $C^1$ on bounded sets as $c\downarrow0$. This has a unique simple
real zero. Hence exactly one simple interior zero persists for
small $c$ and then for small $\eps$.

For $N=0$ take $A=u$, $B=2+u$ and $f=u^3$. A nonzero closed
solution would give $\int_{-1}^1 B/x\dd u=-\int_{-1}^1 A\dd u=0$
by integration of $(x^{-2})'$, impossible since $B>0$. Also
$G(0)\ne0$. In both cases we undo the amplitude scaling and set
$u=2t/T-1$. For any fixed integer $q\ge0$, the fourth generator
$\widetilde f(t)$ can be taken arbitrarily close in $C^q[0,T]$
to $P_3=u^3+u$ for $N\ge1$ or to $P_3=u^3$ for $N=0$. Since $P_3-(2/T)^3t^3$
is at most quadratic in $t$, we can replace $\widetilde f$ in the same span by
\[
 f(t)=t^3+(T/2)^3(\widetilde f(t)-P_3),\qquad
 \|f-t^3\|_{C^q[0,T]}<\eta
\]
for any given $\eta>0$. Its degree is at most $\max(3,2N-2)$.
\end{proof}

The approximation by $t^3$ allows us to enlarge the coefficient
space without changing the equation.

\begin{corollary}\label{cor:dimension}
Fix $T>0$ and an integer $d\ge4$. For each finite prescription in
Theorem~\ref{thm:finite} there is a $d$-dimensional polynomial space
with an ECT basis on $[0,T]$ starting with $1$ and coefficients $A,B$
in the space realizing exactly those fixed points and orders.
Consequently no bound depending only on $d$ holds for the number
of nonzero limit cycles as the space varies, even for simple cycles.
\end{corollary}

\begin{proof}
Dimension four follows from Theorem~\ref{thm:finite}. For $d=n+1>4$
choose $f$ as above with $q=n$ and append $t^4,\ldots,t^n$.
The Wronskian of $1,t,\ldots,t^j$ is $\prod_{i=0}^j i!$.
By compactness all initial Wronskians remain positive on $[0,T]$
for sufficiently small $\eta$. For any initial segment
$g_0,\ldots,g_j$ with $j\ge1$ we have
\[
 \frac{\operatorname{Wr}(g_0,\ldots,g_j)}{g_0^{j+1}}
 =\operatorname{Wr}\big((g_1/g_0)',\ldots,(g_j/g_0)'\big).
\]
Thus dividing by the positive first function and differentiating
preserves positivity of the initial Wronskians of the shorter list.
If a nonzero linear combination has $j+1$ zeros with multiplicity,
its quotient by $g_0$ has as many. By Rolle's theorem the derivative
has at least $j$ zeros, counting endpoint multiplicities. It cannot
vanish identically since the quotient has a zero. Iteration would
give a nontrivial multiple of a positive function with a zero.
This proves the ECT bound. Taking $m_0=2$ and arbitrarily many
distinct nonzero points of order one proves the last assertion.
\end{proof}
\section{Cycles approaching both ends of a bounded return domain}
\label{sec:infinite}
For Theorem~\ref{thm:infinite} we construct a single smooth
generator by successive changes on disjoint intervals approaching
$u=0$. We integrate outwards from $u=0$. Each change creates a contact
on each side of the zero solution. To make the successive changes
small in increasingly many derivatives, we also raise the order of
agreement of the two maps at escape.

\subsection{The outward maps}
Let $a=\sqrt2$, $b=\sqrt2-1$ and $s=u^2$. On
$-1\le u\le\sqrt{1+\kappa}$, for a small $\kappa\ge0$, set
\begin{equation}\label{eq:smooth}
 B=-2bu,\qquad A=-2u(as+g_j(s)),\qquad
 j=L\ (u<0),\quad j=R\ (u>0).
\end{equation}
We choose $g_L,g_R$ smooth, flat at $s=0$, supported in $[0,1)$
and small in $C^3$. Thus the two formulas for $A$ join smoothly
at zero with the jet of $-2au^3$. Since $A'''$ stays negative,
$(1,u,u^2,A)$ is ECT. We may assume $as/2\le as+g_j(s)\le3as/2$.

For sign $\theta$ let $(\alpha_\theta,\beta_\theta)$ equal
$(\sqrt2,1)$ for $+$ and $(1,\sqrt2)$ for $-$. We omit $\theta$
when working on one branch. Since $\alpha-\beta=\theta b$ and
$\alpha\beta=a$, the equation for $v=1/|x|$ in outward time is
\begin{equation}\label{eq:out}
 \frac{\dd v}{\dd s}=\alpha-\beta+\frac{as+g_j(s)}v,\quad
 v(0)=h>0,\qquad Y_{j,\theta}(h)=v(S_j)
\end{equation}
with $S_L=1$, $S_R=1+\kappa$. At $v=s/2$ the right side exceeds
$1/2$, so
\[
 v\ge s/2,\qquad h-bs\le v\le h+(b+3a)s.
\]
Hence both maps exist for every $h>0$, have finite positive limits
at zero and are unbounded at infinity. Their derivatives are
$\exp(-\int_0^{S_j}(as+g_j)/v^2\dd s)>0$. The two arcs in $u$
have derivative zero at the join. By \eqref{eq:outmatch},
\begin{equation}\label{eq:bounded}
 \cD=\big(-1/Y_{L,-}(0),\,1/Y_{L,+}(0)\big).
\end{equation}
At either end $h\downarrow0$, so it is the amplitude at $u=0$
that tends to infinity.

\subsection{A regular coordinate at escape}
For $g_j=0$ we can integrate \eqref{eq:out} explicitly. The resulting
first integral also gives a coordinate in which to interpolate the
perturbed maps. Put
\[
 q=\beta/\alpha,\quad \lambda=1+q,\quad C=\alpha+\beta,\qquad
 Z=\chi_s(v)=(v-\alpha s)(v+\beta s)^q .
\]
Since $\partial_v\chi_s=\lambda v(v+\beta s)^{q-1}$, we obtain
\begin{equation}\label{eq:Z}
 \begin{aligned}
 \frac{\dd Z}{\dd s}&=g_j(s)X_s(Z),&
 X_s(Z)&=s^{\lambda-2}F(Z/s^\lambda),\\
 F(\zeta)&=\lambda R^{q-1},&
 (R-C)R^q&=\zeta,\qquad R>\beta .
 \end{aligned}
\end{equation}
Here $R=(v+\beta s)/s$ for $s>0$. The derivative of $(R-C)R^q$
is $\lambda R^{q-1}(R-\beta)>0$. This branch is analytic for
$\zeta\ge0$ and across zero. With $g_j=0$ we have $Z=h^\lambda$,
and $Z=0$ corresponds to $v=\alpha s$.

At a finite stage the supports stay away from zero. Write
$E_{j,\theta}(Z)$ for the final $v$ obtained from the initial
coordinate $Z$, by \eqref{eq:Z} followed by $\chi_{S_j}^{-1}$.
The maps are analytic near $Z=0$ with positive derivatives. Indeed,
we may start at $v=\alpha s$ at a positive time before the first
support and use $v\ge s/2$ thereafter. The solution stays positive
also for nearby negative $Z$. Our inductive condition on the two
relative maps is
\begin{equation}\label{eq:outer}
 \Delta_\theta=E_{L,\theta}^{-1}\circ E_{R,\theta},\qquad
 \Delta_\theta(Z)=Z+O(Z^m),\qquad m\ge2.
\end{equation}
When $\kappa=0$ and both supports are empty we have $\Delta_\theta=\id$.
For $M=2$ we choose $\kappa>0$ at the first insertion
(Section~\ref{sec:insertion}).

Choose $[\rho,2\rho]$ strictly before the old supports in outward
time. We add to each $g_j$ a function given there by
\begin{equation}\label{eq:dilate}
 s=\rho t,\qquad g_j(s)=\rho p_j(t),\qquad Z=\rho^\lambda z,
 \qquad p_j\in C^\infty_c(1,2).
\end{equation}
Let $T_\theta(p)$ be the transition from $1$ to $2$ for
$\dd z/\dd t=p(t)X_t(z)$, as follows from \eqref{eq:Z}. For small
$p$ it is analytic near $[0,1]$ and close to the identity. The new
relative map in these units is
\begin{equation}\label{eq:insert}
 U_\theta^*=T_\theta(p_L)^{-1}\circ \Delta_\theta^\rho\circ T_\theta(p_R),
 \qquad
 \Delta_\theta^\rho(z)=\rho^{-\lambda_\theta}
 \Delta_\theta(\rho^{\lambda_\theta}z).
\end{equation}
Indeed the new final map in $z$ on side $j$ is
$z\mapsto E_{j,\theta}(\rho^{\lambda_\theta}T_\theta(p_j)(z))$.
Taking the inverse left map after the right one gives \eqref{eq:insert}. We want $U_\theta^*-\id$ to vanish through degree
$m$ at $0$ and to have a zero of prescribed order at $1$. The latter
corresponds to $h=\rho$ for both signs.

The coefficients of $X_t$ at zero will distinguish the two signs.
For $F_n=[\zeta^n]F$ we have $F_0=\lambda C^{q-1}$ and
\begin{equation}\label{eq:Fcoeff}
 F_n=\frac{\lambda(q-1)}n[z^{n-1}](C+z)^{q-2-qn}\ne0
 \qquad(n\ge1).
\end{equation}
Indeed $r=R-C$ solves $r=\zeta(C+r)^{-q}$. We use the form of
Lagrange inversion
\begin{equation}\label{eq:lagrange}
 [\zeta^n]G(r(\zeta))
 =\frac1n[z^{n-1}]G'(z)\varphi(z)^n,\qquad r=\zeta\varphi(r).
\end{equation}
For analytic germs with $r(0)=0$, $\varphi(0)\ne0$ and $n\ge1$,
this follows by taking the residue of
$\zeta^{-n}\dd G(r(\zeta))$ at zero in the two coordinates.
Taking $G(z)=\lambda(C+z)^{q-1}$ gives \eqref{eq:Fcoeff}, whose
exponent is negative and whose prefactor is nonzero.

\subsection{A common coordinate near the zero solution}
Earlier contacts have fixed $h>0$, so at entry to the new interval
$z=(h/\rho)^{\lambda_\theta}\to\infty$ as $\rho\downarrow0$. For $Z>0$ put
$\omega=\theta Z^{-1/\lambda_\theta}$ and
$w=\theta z^{-1/\lambda_\theta}=\rho\omega$.
At $t=1$ we have $Z=h^{\lambda_\theta}$ and $\omega=\theta/h$.
For either sign the interpolation points are
\[
 \begin{array}{cccc}
 \text{escape} & \text{new contact} & \text{earlier contact} & \text{zero solution}\\
 h\downarrow0 & h=\rho & h=h_j>0\text{ fixed} & h\to\infty\\
 z=0 & z=1 & w=\theta\rho/h_j & w=0 .
 \end{array}
\]
To express both transitions by one analytic germ at $w=0$,
we use $q=q_+=1/\sqrt2$ and $\lambda=1+q$ on both branches.
The signed reciprocal $V=\theta v/\rho$ satisfies
$V'=b+(at+p(t))/V$. Setting $(V+t)w=H(tw)$ gives
\begin{equation}\label{eq:large}
 (H(\tau)-C\tau)H(\tau)^q=1,\qquad H(0)=1,\qquad
 w'=-p(t)w^3 H(tw)^{q-1}.
\end{equation}
For $w>0$ the first relation follows from
$(V-\sqrt2\,t)(V+t)^q=w^{-\lambda}$. For $w<0$ the expression
for $z$ is $(-V-t)(-V+\sqrt2\,t)^{1/q}$. Raising it to power $q$
gives $(-V+\sqrt2\,t)(-V-t)^q=|w|^{-\lambda}$, the same relation
for $H$. In both cases implicit differentiation gives
$V\partial_w V=-H(tw)^{1-q}/w^3$. As $w$ is constant when $p=0$,
the term $p/V$ gives the last equation in \eqref{eq:large}.

Every $c_n=[\tau^n]H^{q-1}$ is nonzero. We have $c_0=1$.
Writing $Y=C\tau/H=C\tau(1-Y)^{1/\lambda}$, we apply
\eqref{eq:lagrange} to $(1-Y)^{(1-q)/\lambda}$ to obtain
\[
 c_n=\frac{(q-1)C^n}{\lambda n}
 [Y^{n-1}](1-Y)^{(n-2q)/(1+q)}\qquad(n\ge1).
\]
The exponent is irrational since $q$ is irrational and $n\ne-2$.

Denote the transition of \eqref{eq:large} by $\widehat T(p)$.
To impose conditions that remain independent as old nodes coalesce,
let $\gamma_1,\ldots,\gamma_d$ be a fixed real list with repetitions,
possibly empty. Let $\mathcal L_\rho(p)$ consist of the initial
divided differences of orders $0,\ldots,d-1$ on the nodes
$\rho\gamma_a$ of the analytic function
\begin{equation}\label{eq:old}
 Q_p(w)=\frac{\widehat T(p)(w)-w}{w^3}.
\end{equation}
In any fixed finite-dimensional space of functions $p$, these
differences are analytic in $p,\rho$ near $(0,0)$. Indeed the
order-$j$ difference is
\begin{equation*}\tag{\theequation a}\label{eq:contour}
 \frac1{2\pi\mathrm i}\oint
 \frac{Q_p(w)\dd w}{\prod_{a=1}^{j+1}(w-\rho\gamma_a)}
\end{equation*}
on a small positively oriented circle. At $\rho=0$ we obtain the
first $d$ Taylor coefficients.

\subsection{Independent variations of the two transitions}
We first set $\Delta_\theta^\rho=\id$ in \eqref{eq:insert}. The two
degree-one conditions at escape have proportional differentials
at $p_L=p_R=0$. We recover the missing direction by taking a small
common perturbation before varying the right transition alone.

\begin{lemma}\label{lem:control}
Fix the list $(\gamma_a)_{a=1}^d$ and integers $m\ge2$, $k_\pm\ge1$.
One can choose an analytic family $p_L(\sigma,\rho)$ near $(0,0)$
in a finite-dimensional subspace of $C^\infty_c(1,2)$ and a
finite-dimensional subspace $\mathcal W\subset C^\infty_c(1,2)$
with the following properties. We have $p_L(0,\rho)=0$ and
$\mathcal L_\rho(p_L)=0$.
For $p_R=p_L+e$, $e\in\mathcal W$, put
\[
 U_\theta=T_\theta(p_L)^{-1}\circ T_\theta(p_R).
\]
Consider the Taylor coefficients of $U_\theta-\id$ at $0$ through
degree $m$ and at $1$ through degree $k_\theta$ for both signs,
including constant terms, together with $\mathcal L_\rho(p_R)$.
For sufficiently small $\sigma,\rho>0$ their differential in $e$
at zero is an isomorphism with inverse norm $O(1/\sigma)$.
\end{lemma}

\begin{proof}
We first identify the two proportional rows. We then choose a common
perturbation preserving the divided differences and differentiate
the rows along it.

\noindent\textbf{Step 1. Rank at the unperturbed maps.}
We differentiate in $e$ at $(\sigma,\rho,e)=(0,0,0)$.
The variation of $T_\theta$ in direction $e$ is
$\int_1^2 e(t)X_t(z)\dd t$. Thus the rows at $z=0$ are given by
\begin{equation}\label{eq:row}
 F_{\theta,n}t^{\lambda_\theta(1-n)-2},\qquad 0\le n\le m .
\end{equation}
Since $\lambda_-/\lambda_+=\sqrt2$, only the exponent $-2$ in
\eqref{eq:row} occurs twice, at $n=1$. None is a nonnegative integer. The rows of
the differential of $\mathcal L_0$ at $p_R=0$ are $-c_nt^n$,
$0\le n<d$, by \eqref{eq:large}.

To check independence of the rows at $z=1$ modulo these powers,
extend a putative relation from $(1,2)$ to all $t>0$ by analyticity.
For large $t$ expand $X_t$ by \eqref{eq:Z}. If $a_{\theta,j}$
multiply the rows of order $j$ at $1$, then for each $n>m$ the
coefficient of $t^{\lambda_\theta(1-n)-2}$ in the relation is
\[
 F_{\theta,n}\sum_{j=0}^{k_\theta}a_{\theta,j}\binom nj .
\]
These powers are distinct. The expansions converge and their
exponents tend to $-\infty$, so we may compare largest remaining
exponents successively. By \eqref{eq:Fcoeff} the polynomial in $n$
for each sign vanishes identically, whence all $a_{\theta,j}=0$.
After dropping one row with exponent $-2$, the family is independent.

\noindent\textbf{Step 2. A common perturbation.}
By independence of the indicated powers on $(1,2)$ we can choose
$\phi\in C^\infty_c(1,2)$ with
\begin{equation}\label{eq:profile}
 \int_1^2 t^n\phi(t)\dd t=0\quad(0\le n<d),\qquad
 \int_1^2 t^{\lambda_+-2}\phi(t)\dd t=1 .
\end{equation}
We add to $\sigma\phi$ a linear combination of $d$ test functions
on which the differential of $\mathcal L_0$ at $p_L=0$ is invertible.
By the implicit function theorem the equation $\mathcal L_\rho(p_L)=0$
determines the coefficients analytically near $(0,0)$. They vanish
at $\sigma=0$ and have zero $\sigma$ derivative at $(0,0)$ by
\eqref{eq:profile}. Thus $\partial_\sigma p_L(0,0)=\phi$.

\noindent\textbf{Step 3. Separation of the two degree-one rows.}
On one branch write $P_t$ for the transition from $1$ to $t$ at
the common function $p_L$. The variation of $U_\theta$ has kernel
$X_t(P_t(z))/P_t'(z)$, since the derivative from $t$ to $2$ cancels
against the derivative of the inverse transition. At $(\sigma,\rho)
=(0,0)$ we have
$\partial_\sigma P_t(z)=\int_1^t\phi(\tau)X_\tau(z)\dd\tau$.
Differentiating the kernel in $\sigma$ there and then in $z$ at
zero gives
\begin{equation}\label{eq:bracket}
 \int_1^t\phi(\tau)
 \big(X_\tau(0)X_t''(0)-X_\tau''(0)X_t(0)\big)\dd\tau .
\end{equation}
Divide each degree-one row at $0$ by $F_{\theta,1}$ and subtract
the minus row from the plus row. The difference is zero at
$\sigma=0$ for every small $\rho$. Its $\sigma$ derivative at
$(0,0)$ vanishes before the support of $\phi$. After that support
it is a combination of the four distinct powers
$t^{-\lambda_\theta-2}$ and $t^{\lambda_\theta-2}$ by
\eqref{eq:bracket}. In particular the coefficient of
$t^{-\lambda_+-2}$ is $2F_{+,0}F_{+,2}/F_{+,1}\ne0$ by
\eqref{eq:profile}. This derivative cannot be a combination of
the other rows, which are analytic throughout $(1,2)$.

The resulting limiting functions give independent functionals on
$C^\infty_c(1,2)$ by the fundamental lemma of the calculus of
variations. Let $\mathcal W$ be spanned by preimages of the coordinate
vectors. Dividing the difference row by $\sigma$ gives a matrix on
$\mathcal W$ converging jointly as $(\sigma,\rho)\to(0,0)$ to the
invertible limiting matrix, since that row vanished along $\sigma=0$.
Undoing the row operations gives the asserted inverse bound.
\end{proof}

\subsection{Preserving earlier contacts at each insertion}\label{sec:insertion}
We now restore the outer maps in \eqref{eq:insert}. At stage $n$
let $h_j>0$, $1\le j<n$, be the distinct reciprocal amplitudes
already chosen at $u=0$. Take as the list for $\mathcal L_\rho$
first $M-2$ zeros and then
\begin{equation}\label{eq:oldlist}
 \theta/h_j\quad\text{repeated }k_{\theta,j}+1\text{ times},
 \qquad 1\le j<n,\quad\theta=\pm1.
\end{equation}
Vanishing of all the differences on a half preserves the identity
jet of its new transition through degree $M$ at $w=0$ and through
degree $k_{\theta,j}$ at $w=\theta\rho/h_j$, by \eqref{eq:old}.

For this stage write $k_\theta=k_{\theta,n}$ and set
\[
 N=3+\max(m,k_+,k_-),\qquad
 \lambda_*=\min_\theta\lambda_\theta,\qquad
 \delta=\rho^{\lambda_*(m-1)} .
\]
Whenever \eqref{eq:outer} holds, \eqref{eq:insert} gives
$\Delta_\theta^\rho-\id=O(\delta)$ in $C^N(I)$ on a fixed compact
neighborhood $I$ of $[0,1]$. Initially the supports are empty and
$\Delta_\theta=\chi_1\circ\chi_{1+\kappa}^{-1}$. At this first
stage take $K=1$ in Lemma~\ref{lem:insert} below. For $M\ge3$ we
take $\kappa=0$ and the relative maps are the identity.
For $M=2$ we need $\kappa>0$, so $\Delta_\theta(0)>0$.
In this case we first choose $\rho$ sufficiently small for $K=1$.
By continuity at this fixed $\rho$ we can then take $\kappa>0$
so small that
$\|\Delta_\theta^\rho-\id\|_{C^N(I)}\le\delta$ for both signs.
We keep this $\kappa$ thereafter.

\begin{lemma}\label{lem:insert}
Fix $K>0$ and signs $\eta_\theta=\pm1$. For every sufficiently
small $\rho>0$ for which
$\max_\theta\|\Delta_\theta^\rho-\id\|_{C^N(I)}\le K\delta$
there are $p_L,p_R\in C^\infty_c(1,2)$ of size
$O_\ell(\delta^{1/3})$ in each fixed $C^\ell$ norm such that
\begin{equation}\label{eq:target}
 U_\theta^*(z)-z=
 \begin{cases}
  O(z^{m+1}) & (z\to0),\\
  \eta_\theta\delta(z-1)^{k_\theta}
      +O((z-1)^{k_\theta+1}) & (z\to1).
 \end{cases}
\end{equation}
Both $\widehat T(p_L)$ and $\widehat T(p_R)$ agree with the
identity through degree $k_{\theta,j}$ at $w=\theta\rho/h_j$ for
\eqref{eq:oldlist}. For $M\ge3$ they satisfy
\begin{equation}\label{eq:hat}
 \widehat T(p_L)(w)=w+O(w^{M+1}),\qquad
 \widehat T(p_R)(w)=w+\nu w^M+O(w^{M+1})
\end{equation}
at zero, where $\nu=\delta$ for $n=1$ and $\nu=0$ for $n>1$.
\end{lemma}

\begin{proof}
Take $\sigma=\delta^{1/3}$ in Lemma~\ref{lem:control}. Set all
divided differences to zero on both halves, with one exception.
At the first stage for $M\ge3$ the final difference on the right
is to be $\delta$. The nodes then consist entirely of zeros and
the final difference is $[w^{M-3}]Q_{p_R}$. Thus these requirements
give the desired jets by Hermite interpolation. The left conditions
already hold.

Replace $U_\theta$ in Lemma~\ref{lem:control} by $U_\theta^*$, keep
$\mathcal L_\rho(p_R)$, and let $\Phi(e)$ be the resulting vector
minus the targets. On a fixed small ball in $\mathcal W$ the change
from $\Delta_\theta^\rho=\id$ is $O(\delta)$ through two derivatives
in $e$. This follows by the chain rule in \eqref{eq:insert} and
the $C^N(I)$ hypothesis, since the transitions and local inverses stay
close to the identity on fixed neighborhoods of $0$ and $1$.
The second derivatives are uniformly bounded. For the divided
differences this follows from \eqref{eq:contour}.

In particular $\Phi(0)=O(\delta)$ and $J=\Phi'(0)$ has
$\|J^{-1}\|=O(1/\sigma)$ by Lemma~\ref{lem:control} and
$\delta/\sigma\to0$. On the ball of radius $C_0\delta/\sigma$
the derivative of $e\mapsto e-J^{-1}\Phi(e)$ has norm
$O(C_0\delta/\sigma^2)=o(1)$. For fixed large $C_0$ the image
of zero has norm at most half the radius. Contraction gives a
solution of size $O(\delta/\sigma)$. Since $p_L=O(\sigma)$ and
the functions lie in fixed finite-dimensional spaces at this
stage, we obtain the stated bounds.
\end{proof}

\subsection{The limit at the interior time}
Undoing the dilation in \eqref{eq:target} gives \eqref{eq:outer}
with $m$ increased by one. Thus the available power of $\rho$ in
the estimate for the perturbation increases at each stage. We use
it to obtain smoothness at $u=0$.

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
We first choose the scales, then verify the prescribed contacts
and the order at the zero solution.

\noindent\textbf{Step 1. Convergence.}
At stage $n\ge1$ take $m=9+n$ and
$\eta_\theta=s_{\theta,n}(-\theta)^{k_{\theta,n}-1}$ in
Lemma~\ref{lem:insert}. Set $h_n=\rho<1/4$, taking also
$\rho<h_{n-1}/4$ if $n>1$. The increments in \eqref{eq:dilate},
extended by zero, have $C^\ell$ norms bounded by a stage-dependent
constant times
\[
 \rho^{1-\ell+\lambda_*(m-1)/3}.
\]
The exponent is positive for $0\le\ell\le\lfloor m/3\rfloor$.
For any fixed small $\epsilon>0$ we can therefore choose $\rho$
so that all these norms are at most $\epsilon 2^{-m}$.
For each fixed $\ell$ the series converges in $C^\ell$, and the limit functions
are flat at zero. For small $\epsilon$ we have $A'''<0$ and
$as/2\le as+g_j(s)\le3as/2$ for $j=L,R$, as required for the ECT
property and the return domain \eqref{eq:bounded}.

\noindent\textbf{Step 2. Nonzero contacts.}
Just after insertion at $\rho=h_n$ put
$R_\theta(z)=\theta/Y_{L,\theta}(\rho z^{1/\lambda_\theta})$.
By \eqref{eq:outmatch} and \eqref{eq:insert},
\[
 \Pi(R_\theta(z))=R_\theta(U_\theta^*(z))\qquad(z\text{ near }1).
\]
Writing $r_*=R_\theta(1)$ and using \eqref{eq:target} gives
\[
 \Pi(r)-r=\eta_\theta\delta R_\theta'(1)^{1-k_\theta}
 (r-r_*)^{k_\theta}+O((r-r_*)^{k_\theta+1}).
\]
Since $\sgn R_\theta'(1)=-\theta$, the leading sign is $s_{\theta,n}$.

A later interval at scale $\rho'$ precedes all earlier ones.
In $w=\theta\rho'/h$ both new transitions agree with the identity
through order $k_\theta$ at $h=h_n$. This change of variable is
locally invertible. Both final maps therefore retain their jets
in $h$ there, and so does the return at the same initial value. These
identities pass to the limit by smooth dependence on $h$ in
\eqref{eq:out}. Indeed, $v\ge\max(s/2,h-bs)$ is bounded away from
zero near each fixed $h_n>0$. As $h_n\downarrow0$, strict increase
of $Y_{L,\theta}$ gives monotone convergence of the initial values
to the endpoints in \eqref{eq:bounded}.

\noindent\textbf{Step 3. The origin.}
For $M=2$ use $\int B\dd u=-b\kappa\ne0$ in \eqref{eq:reduced}.
For $M\ge3$ let $\Psi_L,\Psi_R$ be the transitions in the original
coordinate $\omega=Z^{-1/\lambda_+}$, initially $1/h$ on the positive
branch. Fix $\rho=h_1$ and the corresponding $\delta$. At this first
stage $w=\rho\omega$, so $\Psi_j(\omega)=\rho^{-1}\widehat T(p_j)(\rho\omega)$.
By \eqref{eq:hat},
\[
 \Psi_L(\omega)=\omega+O(\omega^{M+1}),\qquad
 \Psi_R(\omega)=\omega+\delta\rho^{M-1}\omega^M+O(\omega^{M+1}).
\]
Later insertions preserve both jets through degree $M$ by \eqref{eq:hat}.
Both halves end at $s=1$, where the change to amplitude is
$J(\omega)=\omega/(H(\omega)-\omega)=\omega+(1-\sqrt2)\omega^2+O(\omega^3)$ since
$H'(0)=\sqrt2$ by \eqref{eq:large}. Thus \eqref{eq:outmatch} gives
\[
 \Pi=(J\circ\Psi_R)\circ(J\circ\Psi_L)^{-1}
     =J\circ(\Psi_R\circ\Psi_L^{-1})\circ J^{-1}.
\]
Since $J'(0)=1$, at every stage
$\Pi(r)-r=\delta\rho^{M-1}r^M+O(r^{M+1})$.
The variational equations give continuity of the return jets at zero in the
uniform norm of $A,B$. Thus $m(0)=M$ in the limit. We rescale time
to $[0,T]$.
\end{proof}
\section{A global return with high order contact at infinity}
\label{sec:analytic}
In Theorem~\ref{thm:infinite} escape at an interior time limits
the return domain. To prove Theorem~\ref{thm:halfopen} we instead
integrate inwards from the two endpoints. We first construct a
polynomial equation on $[-1,1]$ with a return defined on $\R$,
no negative fixed points and high order agreement of the two inward
maps at infinite positive amplitude. We take $A(u)=u$ throughout
this construction.

\subsection{The inward maps at zero reciprocal amplitude}
Let $t=1-|u|$ and put
\[
 a(t)=1-t,\qquad g_L(t)=-B(-1+t),\qquad g_R(t)=B(1-t).
\]
For $\theta=\pm1$ the reciprocal $y=1/|x|$ now satisfies
\begin{equation}\label{eq:inward}
 y'=a(t)/y+\theta g_j(t),\quad y(0)=h>0,\qquad
 Y_{j,\theta}(h)=y(1),\qquad j=L,R .
\end{equation}
Assume $B$ is smooth with $\|B\|_\infty<1/4$. Up to $t=1/2$
we have $y\ge\sqrt t/2$ by comparison at this barrier. Thereafter
$y'\ge-1/4$ suffices to keep $y$ positive. Also $y\ge h-1/4$
and $(y^2)'\le C(1+y^2)$. Thus the maps exist for all $h>0$,
are unbounded, and have positive derivatives by the variational
equation. At the join the two derivatives in $u$ both equal
$-\theta B(0)$.

Write $D_\theta=Y_{R,\theta}-Y_{L,\theta}$. At infinity, integration
of \eqref{eq:inward} gives
\begin{equation}\label{eq:inwardends}
 D_\theta(+\infty)=\theta\int_{-1}^1 B(u)\dd u.
\end{equation}
In fact the equation for $y-h$ has the regular term
$a h^{-1}/(1+(y-h)h^{-1})$ and is analytic in $1/h$ near zero.

At the other end we invert the equation near $(t,y)=(0,0)$.
Suppressing the sign in $z_j$, set
\begin{equation}\label{eq:invert}
 \frac{\dd t}{\dd y}=\frac{y}{1-t+\theta g_j(t)y},\qquad
 t(h)=0,\qquad z_j(h)=-t(0)=h^2/2+O(h^3).
\end{equation}
For any fixed finite order of differentiation we may extend $g_j$
to $t<0$ by a sufficiently long Taylor polynomial. The jets of the
maps from $h>0$ are independent of the extension. Starting instead
at $y=0$, $t=-z$ in \eqref{eq:invert}, let $E_{j,\theta}(z)$ be the
terminal value of $y$ at $t=1$. Then
\begin{equation}\label{eq:intercept}
 Y_{j,\theta}(h)=E_{j,\theta}(z_j(h)),\qquad E_{j,\theta}'(0)>0 .
\end{equation}
Indeed, at a fixed small $y>0$ the derivative of $t$ in $z$ is
strictly negative. On changing back at a fixed small $t>0$ we
obtain a positive derivative of $y$ in $z$, which stays positive
up to $t=1$. The maps are smooth at $h=0$, analytic there for
polynomial $B$. Each finite jet depends continuously on $B$ in a
sufficiently high $C^d$ norm. For two admissible coefficients
$B,\widetilde B$ we have, with the norms taken over $h\in[0,+\infty]$
on the left and $u\in[-1,1]$ on the right,
\begin{equation}\label{eq:uniformD}
 \|\widetilde D_\theta-D_\theta\|_\infty
 \le 2\|\widetilde B-B\|_\infty .
\end{equation}
In fact the equation for $\widetilde y-y$ on each half has
linear coefficient $-a/(\widetilde y y)\le0$ and forcing
$\theta(\widetilde g_j-g_j)$. Integration gives the estimate for
$h>0$, and continuity includes both endpoints.

To raise the order of $D_+$ at $h=0$ we will need only its even
coefficients. Suppose for an integer $m\ge1$ that
\begin{equation}\label{eq:agree}
 g_R(t)-g_L(t)=O(t^m)\qquad(t\to0).
\end{equation}
Along \eqref{eq:invert} we have $|t|=O(h^2)$ for $0\le y\le h$.
At the same $t$ the right sides differ by $O(y^2h^{2m})$.
Gronwall's inequality gives $z_R-z_L=O(h^{2m+3})$.
Thus $D_+(h)$ equals $(E_{R,+}-E_{L,+})(z_L(h))$ up to this
error. Its first nonzero term below degree $2m$ would have even
degree. In particular
\begin{equation}\label{eq:evens}
 [h^{2j}]D_+=0\quad(0\le j<m)
 \qquad\Longrightarrow\qquad D_+(h)=O(h^{2m}).
\end{equation}

We will maintain the conditions
\begin{equation}\label{eq:alldomain}
 D_+(0)=0,\qquad D_-(h)<0\quad(0\le h\le+\infty).
\end{equation}
For both signs $Y_{L,\theta}(0)\ge Y_{R,\theta}(0)$, so
\eqref{eq:inmatch} gives $\cD=\R$ and no negative fixed point.
Moreover $\int B\dd u>0$ by \eqref{eq:inwardends}. Hence $m(0)=2$
and the displacement is positive just to the right of zero.

\subsection{A strict sign on the negative branch}
We first impose the even equations in \eqref{eq:evens} at the
level of a first variation. The choice $m=9$ permits a strict
inequality at $h=0$ that will separate the two signs.

\begin{lemma}\label{lem:seed}
There is a polynomial $B$ with $\|B\|_\infty<1/4$ satisfying
\eqref{eq:agree} for $m=9$ and \eqref{eq:alldomain}, with
$D_+(h)>0$ for $0<h\le+\infty$ and $\ord_0D_+=2m$.
It satisfies $B'>0$, $B'''>0$, $B(-1)<0<B(1)$ and $B(0)\ne0$.
The function $uB'-B$ has a unique zero, simple and interior.
\end{lemma}

\begin{proof}
We vary an odd coefficient, cancel the first $m$ even Taylor
coefficients of $D_+$ and then separate the signs on the two branches.

\noindent\textbf{Step 1. Variation of the terminal values.}
Let $s=1-u^2=2t-t^2$ and set
\[
 B(u)=\lambda(u+u^3)+\eps p(u),\qquad p(u)=-s^m q(s)
\]
for a polynomial $q$ of degree $m$ to be chosen. Then
$g_R-g_L=2\eps p(1-t)$, so \eqref{eq:agree} holds. At $\eps=0$
both $g_j$ equal $\lambda a(2-s)$, hence $D_\theta=0$ identically.
Let $y_\gamma$ solve $y_\gamma'=a/y_\gamma+\gamma a(2-s)$ with
$y_\gamma(0)=h$. Variation of constants gives
\begin{equation}\label{eq:seedkernel}
 \begin{aligned}
 M_\theta(h)&=\left.\frac{D_\theta(h)}{\theta\eps}\right|_{\eps=0}
     =\int_{-1}^1 p(u)K_{\theta\lambda}(1-|u|,h)\dd u,\\
 K_\gamma(t,h)&=\exp\left(-\int_t^1
       \frac{a(w)}{y_\gamma(w,h)^2}\dd w\right).
 \end{aligned}
\end{equation}
Here the quotient denotes its analytic extension in $\eps$. The
two variations add since $p$ is even. The formula extends to $h=0$
by bounded convergence. By \eqref{eq:invert}--\eqref{eq:intercept}
and the equation for $y-h$ at infinity, the quotients and their
parameter derivatives are continuous on the compactified half-line.

\noindent\textbf{Step 2. The even coefficients.}
At $\lambda=0$ the solution is $y_0=\sqrt{h^2+s}$. Thus
$K_0(t,h)=\sqrt{h^2+s}/\sqrt{1+h^2}$. We choose the initial $q$
by the Rodrigues formula
\begin{equation*}\tag{\theequation a}\label{eq:rodrigues}
 s^{3/2}(1-s)^{-1/2}q(s)
   =(-1)^m\frac{\dd^m}{\dd s^m}
       \big(s^{m+3/2}(1-s)^{m-1/2}\big).
\end{equation*}
The product rule gives a polynomial of degree at most $m$ with
$q(1)\ne0$. Integration by parts gives orthogonality to degrees
below $m$ for the weight on the left, so $\deg q=m$. For the
functions used below put
\[
 L(f)=\int_{-1}^1 p(u)\sqrt s\,f(1/s)\dd u.
\]
For $\lambda=0$ we have
$M_\theta(h)=L(\sqrt{1+h^2x})/\sqrt{1+h^2}$. The image measure
in $s$ is $(1-s)^{-1/2}\dd s$. Integration by parts $m$ times yields
\begin{equation}\label{eq:rod}
 L(f)=\int_0^1 s^{1/2}(1-s)^{m-1/2} f^{(m)}(1/s)\dd s.
\end{equation}
Indeed $(\dd/\dd s)^m(s^{m-1}f(1/s))=(-1)^m s^{-m-1}f^{(m)}(1/s)$
by induction, and $m$ is odd. The boundary terms vanish for the
powers through degree $m$ and for $f^{(j)}(x)=O(x^{1/2-j})$ at
infinity, by the endpoint powers in \eqref{eq:rodrigues}.

Thus $L(x^j)=0$ for $0\le j<m$, while $L(\sqrt{1+h^2x})>0$
for $h>0$ and $L(\sqrt{x})>0$. By \eqref{eq:seedkernel}, at
$\lambda=0$ both variations are positive on $(0,+\infty]$ and
have first nonzero coefficient
$\binom{1/2}{m}L(x^m)>0$ at degree $2m$ in $h$. Differentiation
in $h^2$ under the integral through order $m$ is justified by the
factor $s^m$.

Fix the leading coefficient of $q$. Using the analytic extension
in \eqref{eq:seedkernel}, we differentiate
\[
 \big([h^{2j}](D_+/\eps)\big)_{0\le j<m}
\]
with respect to the lower coefficients of $q$ at $\lambda=\eps=0$.
The differential is invertible. After a triangular change of rows,
the tests are integration against $s^{m-1-j}$ for $0\le j<m$
with the positive weight $s^{3/2}(1-s)^{-1/2}$. The implicit
function theorem gives an analytic choice of the lower coefficients
in $\lambda,\eps$ keeping these rows zero. By \eqref{eq:evens}
the adjusted quotient $(D_+/\eps)/h^{2m}$ extends across $h=0$,
including at $\eps=0$. Its value at $h=0$ stays positive.
Away from zero, $D_+/\eps$ remains positive up to $h=+\infty$
by compactness.

\noindent\textbf{Step 3. Separation at infinite amplitude.}
Use the adjusted polynomial at $\eps=0$. For $h=0$ we have
\[
 y_0=\sqrt s,\qquad
 \left.\partial_\gamma y_\gamma\right|_0=2s/3-s^2/5,
\]
by differentiating $\dd y_\gamma/\dd s=1/(2y_\gamma)+\gamma(2-s)/2$
and using the integrating factor $\sqrt s$. For $h>0$ variation
of constants gives $|\partial_\gamma y_\gamma|\le2t$, since the
homogeneous coefficient is nonpositive. This passes to $h=0$
by \eqref{eq:invert}. Since $y_\gamma\ge\sqrt t/2$ near zero,
$|\partial_\gamma(a/y_\gamma^2)|=O(t^{-1/2})$ uniformly.
We may differentiate in \eqref{eq:seedkernel}. For $0<t\le1$,
\[
 \left.\partial_\gamma\log K_\gamma(t,0)\right|_0
   =\tfrac43(1-\sqrt s)-\tfrac2{15}(1-s^{3/2}).
\]
The derivatives of $p$ cancel in $M_--M_+$ at $\lambda=0$.
Since $M_+(0)$ stays zero, we obtain
\begin{equation}\label{eq:signseed}
 \left.\frac{\dd M_-(0)}{\dd\lambda}\right|_0
 =\frac43\left(2L(x^{-1/2})-\tfrac15L(x^{-3/2})\right)>0 .
\end{equation}
Indeed \eqref{eq:rod} gives $L(x^{-1/2})<0$, and the ratio of
the beta integrals is
\[
 \frac{L(x^{-3/2})}{L(x^{-1/2})}
  =(2m+1)\frac{m+2}{2m+5/2}=\frac{418}{41}>10.
\]
By continuity \eqref{eq:signseed} gives
$\partial_\lambda M_-(h)>0$ for small $h,\lambda\ge0$.
Away from $h=0$ we already have positivity of $M_-$ at $\lambda=0$,
including infinity. Thus for fixed small
$\lambda>0$, $M_->0$ on $[0,+\infty]$. Taking $\eps>0$ sufficiently
small gives $D_-<0$ there and the assertions for $D_+$ from Step~2.

With the same order of choices we obtain the norm, derivative and
endpoint inequalities. Also $p(0)=-q(1)\ne0$ persists. Every zero
of $uB'-B$ has $u=O(\eps^{1/3})$ for fixed $\lambda$. Under
$u=\eps^{1/3}w$, $(uB'-B)/\eps$ tends in $C^1$ on bounded sets to
$2\lambda w^3-p_0(0)$, where $p_0$ is taken at $(\lambda,0)$.
The unique real zero of the limit is simple, as required.
\end{proof}
\section{An exhaustive sequence of contacts}\label{sec:exhaustion}
Starting with Lemma~\ref{lem:seed}, we will replace a zero of order
$2m$ at $h=0$ by one of order $2m+2$ there and a zero of prescribed
order $k$ at a small $h=\rho$. At the scale $\xi=h/\rho$ the old
leading term contributes a monomial in $z=\xi^2$. The perturbation
contributes an integral with kernel $\sqrt{\xi^2+2w}$, the solution
of $V'=1/V$ starting at $\xi>0$, extended to $\xi=0$ by continuity.
We count the zeros of their sum $H(z)$ in \eqref{eq:onecontact}
to exclude extra cycles on this scale.

\subsection{The zeros of the limiting function}
We choose the density so that $H$ vanishes at one and to order
at least $m+1$ at zero.
The zero mean imposed below also reduces the effect of the
perturbation at earlier contacts.

\begin{lemma}\label{lem:onecontact}
Let $m,k\ge1$ be integers and let $b,c$ be nonzero real numbers.
There is a mean-zero $p_*\in C^\infty_c(1,2)$ such that
\begin{equation}\label{eq:onecontact}
 H(z)=bz^m+c\int_1^2 p_*(w)\sqrt{z+2w}\dd w
\end{equation}
has exactly two zeros on $[0,\infty)$, of order $m+1$ at zero and
$k$ at one. On replacing $p_*$ in \eqref{eq:onecontact} by a variable $p$,
consider the Taylor coefficients through degrees $m,k$ at zero
and one, respectively. Their differential is an isomorphism on
some finite-dimensional space of mean-zero test functions
containing $p_*$.
\end{lemma}

\begin{proof}
Write $I(z)=\int_1^2 p_*(w)\sqrt{z+2w}\dd w$. The condition
$H(1)=0$ requires $I(1)=-b/c\ne0$, and cancellation at zero
requires $I(z)=-(b/c)z^m+O(z^{m+1})$. We interpolate the coefficients
of $H$ and count its zeros by two successive Laplace transforms.

\noindent\textbf{Step 1. Interpolation.}
The mean and the coefficients to be set to zero give, up to nonzero
factors, the functions
\begin{equation}\label{eq:sqrtrows}
 1,\qquad w^{1/2-j}\ (0\le j\le m),\qquad
 (1+2w)^{1/2-j}\ (0\le j<k).
\end{equation}
They are independent even if we include $j=k$ in the last group.
A relation extends to $w>0$. The half-integer powers of $w$ cannot
give a function analytic at zero unless all their coefficients
vanish. The other powers are independent by their distinct
exponents in $1+2w$.

Choose $m+k+2$ distinct points in $(1,2)$ at which the evaluation
matrix for \eqref{eq:sqrtrows} is invertible. Such evaluations
span the dual by independence. Replacing them by integration against
nonnegative smooth bumps of mass one in small disjoint neighborhoods
preserves invertibility. The unique combination $p_*$ of the bumps
satisfying the conditions is nonzero since $b\ne0$. It has at most
$m+k+1$ sign changes. Restricted to the mean-zero subspace the
remaining rows give an isomorphism. Independence with the extra
row permits us to add one mean-zero direction to control the
coefficient of degree $k$ at one.

\noindent\textbf{Step 2. Counting zeros.}
Let $f$ be a nonzero integrable real density on the positive half-line
with exponential decay and at most $l$ sign changes. Its Laplace
transform $\mathcal L f(z)=\int_0^\infty e^{-zs}f(s)\dd s$ has at
most $l$ zeros on $[0,\infty)$ with multiplicity. This is immediate
for a density of one sign. Otherwise take $a$ between consecutive
sign intervals. Since
\[
 \frac{\dd}{\dd z}\big(e^{az}\mathcal L f(z)\big)
 =e^{az}\mathcal L\big((a-s)f(s)\big)(z)
\]
and $(a-s)f(s)$ has one fewer sign change, the assertion follows
by induction and Rolle's theorem.

Since $\int_0^\infty(1-e^{-s})s^{-3/2}\dd s=2\sqrt\pi$ and
$\int_1^2 p_*\dd w=0$, we have
\[
 H(z)=bz^m+\int_0^\infty e^{-zs}F(s)\dd s,\qquad
 F(s)=-\frac{c}{2\sqrt\pi\,s^{3/2}}\int_1^2 p_*(w)e^{-2ws}\dd w .
\]
The inner transform has a zero at zero. Thus $F=O(s^{-1/2})$
there, and $F$ has at most $m+k$ zeros on $(0,\infty)$ by the
sign-change bound. It decays exponentially at infinity. Its moments
of orders $0,\ldots,m-1$ vanish by the conditions on $H$.

For $1\le j\le m$ the $j$-fold primitive $F_j$ from zero satisfies
\[
 F_j(s)=\int_0^s\frac{(s-t)^{j-1}}{(j-1)!}F(t)\dd t
       =-\int_s^\infty\frac{(s-t)^{j-1}}{(j-1)!}F(t)\dd t .
\]
Thus $F_j$ vanishes at zero and decays exponentially at infinity.
Each integration reduces the upper bound on interior zeros by one.
Indeed, if we select interior zeros of $F_j$ of total order $l$,
Rolle's theorem starting at zero gives at least $l$ zeros of
$F_j'$ up to the last selected zero, including repeated zeros.
There is another extremum afterwards because $F_j$ tends to zero.
For $l=0$ this last argument applies on the whole half-line. The primitive cannot be identically zero
on a tail by analyticity on $(0,\infty)$ and $F\ne0$.
Consequently $F_m$ has at most $k$ interior zeros.

Now integration by parts gives
\[
 H(z)/z^m=b+\int_0^\infty e^{-zs}F_m(s)\dd s \qquad(z>0)
\]
with analytic extension across zero. Its derivative is the transform
of $-sF_m$, hence has at most $k$ zeros with multiplicity on
$[0,\infty)$. The prescribed zeros of the quotient at zero and one
therefore exhaust the bound $k+1$ from Rolle's theorem.
\end{proof}

\subsection{An exact polynomial perturbation}
We construct a polynomial perturbation for which the scaled
difference in \eqref{eq:sqrtlimit} tends to $H(\xi^2)$ with $H$
as in \eqref{eq:onecontact}. At each small scale $\rho>0$ we match
the finite lists of coefficients in \eqref{eq:joint} exactly.
For distinct earlier zeros $h_j>0$ of orders $k_j$, let
$\mathcal J(B)$ be the list of Taylor
coefficients of $D_+$ at the $h_j$ through degrees $k_j$, including
the leading nonzero coefficients. We allow the list to be empty.
The old solutions stay away from $y=0$, so these functionals and
their differentials depend continuously on $B$ in the uniform norm.

\begin{lemma}\label{lem:analyticstep}
Let $B$ be polynomial with $\|B\|_\infty<1/4$ satisfying
\eqref{eq:agree} for $m\ge9$. Suppose $D_+$ has order $2m$ at
zero, its only zeros on $(0,+\infty]$ are the finitely many
$h_j$ of orders $k_j$, and $\mathcal J'(B)$ is onto on polynomial
variations.

For each $k\ge1$ and all sufficiently small $\rho>0$ there is
a polynomial change of $B$ preserving $\mathcal J$ and giving
\eqref{eq:agree} with $m+1$. The new difference has order $2m+2$
at zero and exactly one additional zero on $(0,+\infty]$, of order
$k$ at $\rho$. The differential for the enlarged list, including
$\rho$ through degree $k$, remains onto. The change tends to zero
in $C^{\lfloor m/2\rfloor}[-1,1]$ and uniformly on the complex disc
$|(1+u)/2|\le1-\sqrt\rho$.
\end{lemma}

\begin{proof}
We first solve the interpolation problem with a smooth change near
$u=1$ and a polynomial correction at the old points. We then
approximate at fixed $\rho$, solve the equations again with
polynomials and exclude other zeros on three ranges of $h$.

\noindent\textbf{Step 1. Variations at the endpoint and the old points.}
Let $l$ be the length of $\mathcal J$. We choose a linear family
of polynomials $P_v$, $v\in\R^l$, whose jets through degree $m$
vanish at both endpoints and for which
$v\mapsto\mathcal J'(B)P_v$ is invertible.
Indeed, start with independent images by surjectivity. The rows
are integrals against bounded kernels, smooth on each half, by
variation of constants in \eqref{eq:inward} and differentiation at
$h_j>0$. We can cut off the directions near both endpoints with
arbitrarily small changes in their images. We then divide by
$(1-u^2)^{m+1}$, approximate uniformly by polynomials and restore
this factor.

Let $d=[t^m](g_R-g_L)$ and let $\chi$ be a smooth cutoff equal
to one near zero and zero for arguments at least one. In addition
to $\rho^{2m+1}P_v$ on the whole interval, add on the right only
in $t=1-u$ the function
\begin{equation}\label{eq:localend}
 \rho^{2m-3}p(t/\rho^2)-d t^m\chi(t/\rho^2),\qquad
 p\in C^\infty_c(1,2),\qquad\int_1^2 p(w)\dd w=0 .
\end{equation}
This cancels the degree-$m$ mismatch in \eqref{eq:agree}. We use
bounded parameters in any fixed finite-dimensional family of $p$
and $v$. All the following limits include first derivatives in
these parameters.

\noindent\textbf{Step 2. The limit near the new zero.}
Set $b=[h^{2m}]D_+\ne0$ and use a tilde for the change by
$\rho^{2m+1}P_v$ alone. For the full smooth change we claim
\begin{equation}\label{eq:sqrtlimit}
 \frac{D_+^{\rm new}(\rho\xi)}{\rho^{2m}}
 \longrightarrow b\xi^{2m}
   +E_{R,+}'(0)\int_1^2 p(w)\sqrt{\xi^2+2w}\dd w
\end{equation}
on bounded intervals of $\xi\ge0$, with any fixed number of
derivatives. The unperturbed term follows by Taylor expansion.
The polynomial correction contributes $O(\rho^{2m+1})$ before
division by smooth dependence in \eqref{eq:invert}--\eqref{eq:intercept}.

For the local term use $t=\rho^2 w$, $y=\rho V$ up to $w=2$.
The positive right branch satisfies
\[
 \frac{\dd V}{\dd w}=\frac{1-\rho^2w}{V}+
 \rho\widetilde g_R(\rho^2 w)
 +\alpha p(w)-d\beta w^m\chi(w),\qquad V(0)=\xi ,
\]
where $\alpha=\rho^{2m-2}$ and $\beta=\rho^{2m+1}$. Treat
$\alpha,\beta$ temporarily as independent small parameters.
At $\rho=\alpha=\beta=0$ we have $V=\sqrt{\xi^2+2w}$.
The terminal value $V(2)$ depends smoothly on all the variables
even at $\xi=0$, by first using $V$ as independent variable as in
\eqref{eq:invert}. Differentiating $(V^2/2)'$ gives
\[
 \left.\partial_\alpha(V(2)^2/2)\right|_{\rho=\alpha=\beta=0}
   =\int_1^2 p(w)\sqrt{\xi^2+2w}\dd w .
\]

For the remaining passage we use the polynomial base with the
global correction. Solving \eqref{eq:invert} backwards from
$(t,y)=(2\rho^2,\rho V(2))$ for this base gives the intercept
\[
 z=\rho^2(V(2)^2/2-2)+O(\rho^3)
\]
with smooth remainder in $\rho,V(2)$ and the parameters. Indeed,
the inverse right side is $y(1+O(\rho))$ on this segment.
Subtracting the intercept for $\alpha=\beta=0$ therefore multiplies
the variation of $V(2)^2/2$ by $\rho^2$, up to
$O(\rho^3(|\alpha|+|\beta|))$. The derivative of the terminal map
$\widetilde E_{R,+}$ there tends to $E_{R,+}'(0)$. Since
$\rho^2\alpha=\rho^{2m}$ and $\beta=o(\alpha)$, the smooth
expansions give \eqref{eq:sqrtlimit}, including its derivative
assertions.

\noindent\textbf{Step 3. Simultaneous interpolation.}
Take $c=E_{R,+}'(0)>0$ and fix $p_*$ and $H$ from
Lemma~\ref{lem:onecontact}. For $S(\xi)=\rho^{-2m}D_+^{\rm new}(\rho\xi)$
the limit in \eqref{eq:sqrtlimit} depends on $p$ and equals $H(\xi^2)$
at $p=p_*$.

For sufficiently small $\rho>0$ we vary $p$ in the space of
Lemma~\ref{lem:onecontact} and $v$ in $\R^l$, keeping $H$ fixed.
We solve the finite system
\begin{equation*}\tag{\theequation a}\label{eq:joint}
 \begin{aligned}
 [\xi^{2j}]S&=0 &&(0\le j\le m),\\
 [z^j]S(1+z)&=[z^j]H((1+z)^2) &&(0\le j\le k),\\
 \rho^{-2m-1}\big(\mathcal J(B^{\rm new})-\mathcal J(B)\big)&=0 .
 \end{aligned}
\end{equation*}
The only nonzero target is
$[z^k]H((1+z)^2)=2^k H^{(k)}(1)/k!$.
At zero the even coefficients of the limit are the coefficients
in $\xi^2$. At one the change of variable $z\mapsto2z+z^2$ acts
triangularly with diagonal $2^j$. Thus the limiting differential
in $p$ for these two lists is invertible by Lemma~\ref{lem:onecontact}.

For each entry of $\mathcal J$, its variation on the right has a smooth
kernel $W_0(t)$ near zero. By the zero mean in \eqref{eq:localend},
\[
 \rho^{2m-1}\int_1^2 p(w)W_0(\rho^2w)\dd w
 =\rho^{2m+1}W_0'(0)\int_1^2 wp(w)\dd w+O(\rho^{2m+3}).
\]
The cutoff contributes $O(\rho^{2m+2})$. The quadratic remainder
in the uniform norm is $O(\rho^{4m-6})$ by analytic dependence
near each $h_j>0$, also after a first parameter derivative.
Thus the scaled change in $\mathcal J$ tends to
$\mathcal J'(B)P_v+\Lambda(p)$ for a linear map $\Lambda$.

For $X=(p,v)$ let $\mathcal F_\rho(X)$ be the residual vector in
\eqref{eq:joint} (left minus right). Its limit $\mathcal F_0$ is affine
with invertible block triangular derivative $L$. Its zero $X_0$
has first component $p_*$. On a small closed ball about $X_0$,
convergence is $C^1$. Thus
$X\mapsto X-L^{-1}\mathcal F_\rho(X)$ has derivative tending
uniformly to zero and takes $X_0$ to $X_0+o(1)$. For small $\rho$
it contracts the ball into itself. The solution $X_\rho$ tends to
$X_0$ and $D\mathcal F_\rho(X_\rho)$ is invertible.

\noindent\textbf{Step 4. Polynomial approximation at fixed scale.}
Put $z=(1+u)/2$. The terms in \eqref{eq:localend} are supported
where $1-\rho^2\le z\le1$. For fixed small $\rho$ we can approximate
each such smooth function $f$ by real polynomials in any fixed
$C^a[0,1]$ norm, preserving the endpoint jets through degree $m$,
with the polynomials arbitrarily small on $|z|\le1-\sqrt\rho$.

For $N>a$ and $1\le j\le a$ the $j$th derivative of the Bernstein
polynomial of degree $N$ is a Bernstein sum of degree $n=N-j$ with
entries $\frac{N!}{n!}\Delta_{1/N}^j f(i/N)$ for $0\le i\le n$.
The forward difference satisfies
\[
 \Delta_{1/N}^j f(i/N)=\int_{[0,1/N]^j}
 f^{(j)}(i/N+t_1+\cdots+t_j)\dd t_1\cdots\dd t_j .
\]
Since $N!/n!\sim N^j$ and $|i/N+t_1+\cdots+t_j-i/n|\le j/N$, the entries
are $f^{(j)}(i/n)+o(1)$ uniformly in $i$. Under the Bernstein weights
of degree $n$ at $z\in[0,1]$, $i/n$ has mean $z$ and variance
$z(1-z)/n\le1/(4n)=1/[4(N-j)]$. Uniform continuity of $f^{(j)}$
for $0\le j\le a$ gives $C^a$ convergence.

On the disc we have $|1-z|\le2$. In the original polynomial only indices
$N-r$ with $r\le N\rho^2$ contribute. Since
\[
 \sum_{r\le N\rho^2}\binom Nr 2^r
 \le(\rho^2)^{-N\rho^2}(1+2\rho^2)^N,
\]
the modulus is at most $\|f\|_\infty b_\rho^N$ with
\[
 b_\rho=(1-\sqrt\rho)^{1-\rho^2}(\rho^2)^{-\rho^2}(1+2\rho^2)<1 .
\]
Here $\log b_\rho\sim-\sqrt\rho$. For $a\ge m$ the Hermite
interpolation polynomial correcting both endpoint jets tends to
zero on the interval and on the disc, as its degree is bounded.

We apply the approximation to a basis of the functions $p$ in
\eqref{eq:localend} after scaling and to the fixed cutoff term.
At fixed $\rho$ and sufficiently large $a$, the polynomial
approximations give residuals in \eqref{eq:joint} converging to
$\mathcal F_\rho$ in $C^1$ near $X_\rho$ by
\eqref{eq:invert}--\eqref{eq:intercept} and the variational equations.
By contraction we again solve \eqref{eq:joint} exactly, arbitrarily
close to $X_\rho$, with invertible differential. Projecting onto
the enlarged list and undoing the
scalings gives surjectivity on polynomial variations. The endpoint
jets retain \eqref{eq:agree} with $m+1$.

For $j\le\lfloor m/2\rfloor$ the smooth terms in \eqref{eq:localend}
have $C^j$ norms $O_j(\rho^{2m-3-2j})$, which tend to zero. We can
take the approximation errors and the disc norms of these polynomials
below $\rho^{2m+1}$. The fixed polynomial directions $P_v$ have
the prefactor $\rho^{2m+1}$. This proves both smallness assertions.

\noindent\textbf{Step 5. Exclusion on the full half-line.}
Fix a large $M$. On $0\le h\le M\rho$ use the variable $\xi=h/\rho$.
For the polynomial perturbations, $S$ converges to $H(\xi^2)$ in
$C^{\max(2m+2,k)}[0,M]$, since at each fixed $\rho$ we may make
the approximation errors in these scaled norms arbitrarily small.
By \eqref{eq:joint}, $S$ has order $k$ at one. At zero the even
conditions in \eqref{eq:joint} and \eqref{eq:agree}--\eqref{eq:evens}
with $m+1$ give order at least $2m+2$. By Lemma~\ref{lem:onecontact},
$H(\xi^2)$ has exactly these two zeros, of orders $2m+2$ at zero
and $k$ at one. Taylor's formula near them and compactness off
their neighborhoods give the same conclusion for $S$ at small $\rho$.

Choose $h_*>0$ small enough that $|D_+(h)|\ge |b|h^{2m}/2$
for $0<h\le h_*$. On $M\rho\le h\le h_*$ we claim that
\begin{equation}\label{eq:middlegap}
 |D_+^{\rm new}(h)-D_+(h)|
 \le C\big(\rho^{2m-1}(h+\rho)+\rho^{2m+1}\big)
\end{equation}
with $C$ independent of $M$. The parameters stay in the fixed ball
of Step~3. Along the segment between the old and new coefficients
the variation kernel of the positive branch on either half is
\[
 \exp\left(-\int_t^1 a/y^2\dd w\right)
 =\frac{y(t)}{y(1)}\exp\left(\int_t^1 g_j/y\dd w\right)
 \le C_1(h+\sqrt t).
\]
Indeed, integrating $(\log y)'$ gives the equality. The barriers
for \eqref{eq:inward} bound $\int_0^1 1/y\dd w$ uniformly, bound
$y(1)$ from below and give $y(t)\le h+C_2\sqrt t$. On the support
of \eqref{eq:localend} we have $\sqrt t\le\sqrt2\,\rho$, and the
local terms have $L^1$ norm $O(\rho^{2m-1})$. The global change
and approximation errors contribute $O(\rho^{2m+1})$, proving
\eqref{eq:middlegap}. After division by $h^{2m}$ the right side is
at most $C(M^{1-2m}+M^{-2m}+\rho M^{-2m})$. We can first choose
$M$ large and then $\rho$ small to exclude zeros here.

On $[h_*,+\infty]$ we have uniform convergence, convergence of all
required derivatives near the old zeros and exact preservation of
their jets. Taylor's formula there and compactness elsewhere exclude
further zeros.
\end{proof}

\subsection{Exhaustion in the smooth limit}
At each stage the complete list is known. To retain exhaustion
in the limit we control the tail on a growing sequence of compact
sets in the reciprocal variable, including $h=+\infty$.

\begin{proof}[Proof of Theorem~\ref{thm:halfopen}]
Start with Lemma~\ref{lem:seed}. At stage $n\ge1$ apply
Lemma~\ref{lem:analyticstep} with $m=8+n$, $k=k_n$, choosing
$h_n=\rho<1/L_n$ and also $h_n<h_{n-1}/2$ for $n>1$. Require
both norms of the change in that lemma to be at most $\delta 2^{-n}$
for fixed small $\delta>0$. The polynomials converge in every
$C^j[-1,1]$ and locally uniformly in $|(1+u)/2|<1$.
Thus their limit $B$ is smooth on $[-1,1]$ and real analytic on
$[-1,1)$. By smallness in $C^3$ we retain the strict inequalities
on the coefficients in Lemma~\ref{lem:seed}, the single simple zero
of $uB'-B$ and, by \eqref{eq:uniformD}, $D_-<0$ on the compactified
half-line. The equality $D_+(0)=0$ and all prescribed jets pass to
the limit.

After each stage $n$ choose a tolerance $\tau_n>0$ in the $C^1$
norm of $B$ within which preservation of the prescribed jets
excludes further zeros on $[h_n/2,+\infty]$. Such a tolerance exists
by the compactness and Taylor argument in Step~5 of
Lemma~\ref{lem:analyticstep}. At each stage $j>n$ require also that
the $C^1$ change be smaller than $2^{n-j-1}\tau_n$ for every $n<j$.
There are finitely many requirements at any stage, and the sum for
each $n$ is at most $\tau_n/2$. These intervals exhaust
$(0,+\infty]$.

By \eqref{eq:alldomain} and \eqref{eq:inmatch} the return is defined
on $\R$, $m(0)=2$, and the nonzero fixed points are precisely
$r_n=1/h_n$ of orders $k_n$. The displacement is positive just
to the right of zero by \eqref{eq:inwardends}. Its sign immediately
to the right of $r_n$ is the leading sign there, hence
$(-1)^{k_1+\cdots+k_n}$. Since $B'''>0$, $(1,u,u^2,B)$ is ECT on
the closed interval by Rolle's theorem. The function $A=u$ has
a simple zero at zero, distinct from that of $B$, and $W=uB'-B$.
An affine time change completes the proof.
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in
developing and checking mathematical arguments, searching the
literature, preparing and revising the manuscript, and preparing and
running reproducible computational materials. The mathematical
conclusions are based on the arguments presented in the paper. The
author takes responsibility for the manuscript.


\begin{thebibliography}{9}
\bibitem{AGG}
M.~J. \'Alvarez, A.~Gasull and H.~Giacomini,
A new uniqueness criterion for the number of periodic orbits of Abel
equations, \emph{J. Differential Equations} \textbf{234} (2007), 161--176.
\href{https://doi.org/10.1016/j.jde.2006.11.004}{doi:10.1016/j.jde.2006.11.004}.
\href{https://arxiv.org/abs/math/0602468}{arXiv:math/0602468}.

\bibitem{BrY}
M.~Briskin and Y.~Yomdin,
Tangential version of Hilbert 16th problem for the Abel equation,
\emph{Mosc. Math. J.} \textbf{5} (2005), 23--53.
\href{https://doi.org/10.17323/1609-4514-2005-5-1-23-53}{doi:10.17323/1609-4514-2005-5-1-23-53}.

\bibitem{FRY}
J.-P. Francoise, N.~Roytvarf and Y.~Yomdin,
Analytic continuation and fixed points of the Poincar\'e mapping
for a polynomial Abel equation, \emph{J. Eur. Math. Soc.}
\textbf{10} (2008), 543--570.
\href{https://doi.org/10.4171/JEMS/122}{doi:10.4171/JEMS/122}.

\bibitem{HTZ}
J.~Huang, R.~Tian and Y.~Zhao,
A Chebyshev criterion for at most two non-zero limit cycles in Abel
equations, \emph{Nonlinearity} \textbf{39} (2026), 015030.
\href{https://doi.org/10.1088/1361-6544/ae3b8f}{doi:10.1088/1361-6544/ae3b8f}.
Numbering from \href{https://arxiv.org/abs/2506.14091v2}{arXiv:2506.14091v2}.

\bibitem{HTZ2}
J.~Huang, R.~Tian and Y.~Zhao,
On the number of limit cycles in generalized Abel equations with
coefficients having the Chebyshev property, \emph{Canad. J. Math.},
accepted manuscript, online 11 December 2026.
\href{https://doi.org/10.4153/S0008414X26102867}{doi:10.4153/S0008414X26102867}.
Numbering from \href{https://arxiv.org/abs/2608.15618v1}{arXiv:2608.15618v1}.

\bibitem{LinsNeto}
A.~Lins Neto,
On the number of solutions of the equation
$dx/dt=\sum_{j=0}^n a_j(t)x^j$, $0\le t\le1$, for which $x(0)=x(1)$,
\emph{Invent. Math.} \textbf{59} (1980), no.~1, 67--76.
\href{https://doi.org/10.1007/BF01390315}{doi:10.1007/BF01390315}.
\end{thebibliography}
\end{document}